\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{flafter,enumitem,needspace,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{deepblue}{HTML}{134B88}
\definecolor{deepgreen}{HTML}{006556}
\usepackage[colorlinks=true,allcolors=deepblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Length-Preserving Reachability for Regular Word Equations is in P},
 pdfauthor={Yuki Yonemoto},pdfsubject={Word equations and labeled Rauzy classes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\rev}[1]{\widetilde{#1}}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathbb F}
\newcommand{\Rt}{R_{\mathrm{t}}}
\newcommand{\Rb}{R_{\mathrm{b}}}
\newcommand{\pair}[2]{\begin{pmatrix}#1\\#2\end{pmatrix}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Fix}{Fix}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2em}
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{5\baselineskip}}
\title{Length-Preserving Reachability\\for Regular Word Equations is in P}
\author{Yuki Yonemoto\\Kyushu University, Fukuoka, Japan}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
A side of a word equation is linear if each variable occurs at most once
on that side. The equation is regular if both sides are linear.
Day and Manea proved a polynomial diameter bound for the graph of
length-preserving Nielsen moves on regular word equations. They suggested
that reachability in this graph might be decidable in polynomial time.
We give a deterministic $O(n^3)$-time algorithm, where $n$ is the combined
size of the two input equations. For quadratic equations, in which each
variable occurs at most twice in total, we obtain the same time bound
for reachability using only extensions of variables occurring on both
sides. If the initial equation is quadratic and has a linear side, we
can also decide mutual reachability with an arbitrary target under all
Nielsen moves in $O(n^3)$ time.
\end{abstract}

\section{Introduction}\label{sec:introduction}

A word equation is an equality between two words over constants and
variables. In examples of word equations, we use upper-case letters for
variables and lower-case letters for constants.
The satisfiability problem asks whether we can replace the
variables by words of constants so that the two sides become equal.
One way to study this problem is to transform an equation by Nielsen
moves. Each move acts on the first symbols of the two sides
(Section~\ref{subsec:nielsen}). When variable images may be empty,
a quadratic equation is satisfiable precisely when a sequence of moves
takes it to the empty equation~\cite[Proposition 1]{LM}
(see also~\cite[Section 2]{Y}).

\paragraph{Occurrence restrictions and known bounds.}
An equation is \emph{quadratic} if each variable occurs at most twice
in total. It is \emph{regular} if each variable occurs at most once on
each side. On regular equations a Nielsen move either decreases the
size of the equation or preserves it. Every length-preserving move can
be undone by further length-preserving moves. Thus a path consists of
segments within strongly connected components separated by steps that
decrease the size.

Day and Manea~\cite[Sections 8 and 9]{DM} proved a polynomial bound on
the diameter of each such component. The number of vertices can still be
large. For instance, the component of
$X_1\cdots X_d=X_2\cdots X_dX_1$ has $d!/2$ vertices for $d\ge2$
\cite[Lemma 9.2]{DM}. The diameter bound guarantees a short path whenever
the target belongs to the component. Deciding membership without
searching through the possible paths is a separate question.

\paragraph{The problem.}
We are given two regular word equations $E$ and $F$. We ask whether
$E\Rightarrow^* F$, that is, whether a sequence of length-preserving
Nielsen moves takes $E$ to $F$. The two sides are ordered, and all
symbols in the target have prescribed names. Day and Manea~\cite[Section 12]{DM}
suggested that this problem might admit a polynomial-time algorithm.

\paragraph{Main result.}
We answer their question by computing invariants of the two equations.
These invariants agree exactly when the equations lie in the same component.

\begin{theorem}\label{thm:main}
Given two regular word equations $E$ and $F$ of combined size $n$,
one can decide whether $E\Rightarrow^* F$ by length-preserving Nielsen moves
in deterministic $O(n^3)$ time and $O(n^2)$ space.
\end{theorem}

We use a word RAM with one word per symbol (Section~\ref{subsec:paths}).

\paragraph{From equations to permutations.}
In a regular equation we call a variable occurring on both sides
\emph{shared}. To extend a shared variable at the start of one side,
prefix each occurrence with the first symbol of the other side and
cancel the common first symbol (Section~\ref{subsec:nielsen}). Consider
\[
       XaYbZ=YcdZX,\qquad XaYbZ=ZYcdX,\qquad XaYbZ=ZYdcX.
\]
Three extensions of $X$ take the first equation to the second. They move
$Ycd$ as a block. Whenever both sides again start with distinct shared
variables, the word following $Y$ up to the next shared variable on the
right must still be $cd$. This excludes the third equation.

We record the words following the shared variables and retain
only the two orders of these variables. Each block move rotates a prefix.
Restricting to the first pair of prefixes with the same letter set and reversing both prefixes turns each rotation into a right Rauzy
move (Section~\ref{subsec:prefix}).

\paragraph{Why the labels matter.}
An irreducible pair consists of two permutations of the same alphabet
whose nonempty proper prefixes of equal length always have different
letter sets. Right Rauzy moves define a graph on these pairs
(Section~\ref{subsec:rauzy}). In the reduced graph, a simultaneous
renaming of the two rows gives the same vertex. For example, consider
\begin{equation}\label{eq:seven}
     P=\pair{1234567}{7362541},\qquad Q=\pair{1236547}{7342561}.
\end{equation}
Exchanging the names $4$ and $6$ takes $P$ to $Q$. Yet no sequence of
right Rauzy moves takes $P$ to $Q$ with the names fixed
(Example~\ref{ex:sign}).

De Mourgues~\cite[Section 7]{DeM} constructs paths in reduced Rauzy
diagrams. If we follow such a path from a labeled pair, we may reach
a relabeling of the target. Boissy's description of the automorphism
group~\cite{Aut} gives a sign condition on relabelings over a single
reduced vertex. We introduce a determinant that tests this condition
across different reduced vertices without constructing a path.
We combine this test with the classification of reduced classes
described by Delecroix~\cite[Sections 3.3--3.4]{Del} and Boissy's
count of labelings~\cite{Bo}.

\begin{theorem}\label{thm:rauzy}
Given two irreducible labeled pairs on $d$ letters, membership in the same
right Rauzy class can be decided in deterministic $O(d^3)$ time and
$O(d^2)$ space.
\end{theorem}

After elementary comparisons, the test in Theorem~\ref{thm:main} uses at most one
application of Theorem~\ref{thm:rauzy}. Conversely, reversing the rows
of both pairs gives two regular equations.

\paragraph{Extension to quadratic equations.}
The diameter bound for quadratic equations with a linear side
relies on shortening sequences of extensions of shared
variables~\cite[Section 3.1]{Y}. For any two quadratic equations,
we decide whether such a sequence takes the first to the second
(Corollary~\ref{cor:shared}). If one side of the
initial equation is linear, meaning that each variable occurs there at
most once, this yields a test for mutual reachability under all Nielsen
moves (Corollary~\ref{cor:mutual}). Both tests take $O(n^3)$ time.

\paragraph{Organization.}
Section~\ref{sec:preliminaries} fixes notation and defines both kinds
of moves. Section~\ref{sec:bound} derives Theorem~\ref{thm:main} from
two reduction lemmas and Theorem~\ref{thm:rauzy}, then proves the lemmas.
Section~\ref{sec:classes} establishes Theorem~\ref{thm:rauzy}.
Section~\ref{sec:extensions} gives the two consequences for quadratic
equations. Section~\ref{sec:scope} discusses further directions.

\section{Preliminaries}\label{sec:preliminaries}

\subsection{Words and word equations}\label{subsec:words}

Let $\Sigma$ be a finite alphabet of constants and $\mathcal X$ a set of
variables disjoint from $\Sigma$. A word is a finite sequence of symbols
from $\Sigma\cup\mathcal X$. We write $\varepsilon$ for the empty word,
$UV$ for concatenation and $\rev U$ for the reversal of $U$. The
\emph{head} of a nonempty word is its first symbol. Write $|U|$ for
its length, $U_i$ for its $i$th symbol, starting at $1$, and $|U|_s$
for the number of occurrences of $s$.

A word equation is an ordered pair $E=(U,V)$, also written $U=V$.
Its size is $|E|=|U|+|V|$. A word is \emph{linear} if each variable
occurs at most once in it. The equation is regular if both words are
linear and quadratic if $|UV|_x\le2$ for all $x\in\mathcal X$. In this
notation $x\in\mathcal X$ is shared exactly when $|U|_x=|V|_x=1$.
Constants may occur arbitrarily often.

\subsection{Nielsen transformations}\label{subsec:nielsen}

We call the following Nielsen transformations \emph{moves}. We follow
Lin and Majumdar~\cite[Section 3.1]{LM}, making the case of an empty
side explicit as in~\cite[Section 2]{Y}. We write $E\to F$ if one
move takes $E$ to $F$.
\begin{enumerate}
\item \textbf{Erasure.} If $x$ is a variable at either head, erase every occurrence
of $x$ on both sides.
\item \textbf{Cancellation.} Replace $(sU,sV)$ by $(U,V)$ for any
symbol $s$.
\item \textbf{Prefix extension.} Suppose the heads are distinct symbols
$x,y$, with $x$ a variable. Replace all occurrences of $x$ by $yx$
simultaneously on both sides and cancel one leading $y$ on each side.
We call this an \emph{extension of $x$}. The variable $x$ may be on
either side, and $y$ may be a constant or a variable.
\end{enumerate}
Distinct variable heads allow either extension. Equal variable heads
allow erasure or cancellation. If the heads are distinct constants,
no move is possible. With one side empty, the only possible move is
to erase a variable at the other head. The empty equation
$(\varepsilon,\varepsilon)$ has no outgoing move.

Write $E\Rightarrow F$ if $E\to F$ and $|E|=|F|$. We call such
a move \emph{length-preserving}. An extension of a shared variable
is a \emph{shared extension}.

\subsection{Paths and reachability}\label{subsec:paths}

A path is a finite sequence of moves. We allow an empty path and write
$\to^*$ and $\Rightarrow^*$ for the respective reachability relations.
The Nielsen graph of $E$ has the equations reachable from $E$ as vertices
and all Nielsen moves between them as directed edges. The
\emph{length-preserving component} of a regular equation $E$ is the set
of $F$ with $E\Rightarrow^* F$. The \emph{strongly connected component}
of $E$ consists of the vertices $F$ with $E\to^*F$ and $F\to^*E$.
Section~\ref{subsec:blocks} shows that these two sets coincide.

For $n=|E|+|F|$ we count time and space on a RAM with
$O(\log(n+2))$-bit words. Each symbol has an integer identifier
including its type. The two inputs use the same order on identifiers.
For permutations of size $d$ we use $d$ in place of $n$.

\subsection{Labeled pairs and right Rauzy moves}\label{subsec:rauzy}

Let $\A$ be an alphabet of size $d\ge 2$. A \emph{pair} $P=(A,B)$ on
$\A$ consists of two rows, each listing every letter once. It is
\emph{irreducible} if for every $1\le j<d$ the two length-$j$ prefixes
have different sets of letters. In particular the two first letters
are distinct, as are the two last letters.

The \emph{top} right Rauzy move $\Rt$ keeps the upper row, whose last
letter $a$ wins against the last letter $b$ of the lower row. It puts
$b$ immediately after $a$ in the lower row,
\begin{equation}\label{eq:rauzy}
    \pair{A'a}{VaWb}\ \xrightarrow{\ \Rt\ }\ \pair{A'a}{VabW}.
\end{equation}
The bottom move $\Rb$ exchanges the roles of the rows.
Both moves preserve irreducibility and are reversible
(Section~\ref{subsec:prefix}).

The \emph{labeled Rauzy diagram} has irreducible pairs as vertices
and right moves as directed edges. For a permutation $\rho$ of $\A$,
write $\rho P$ for the pair obtained by replacing $i$ by $\rho(i)$
in both rows. Identifying all such relabelings gives the \emph{reduced
diagram}, where $[P]$ denotes the vertex of $P$. The \emph{labeled}
or \emph{reduced class} of a vertex consists of the vertices reachable
from it in the corresponding diagram.
Edges retain their types, even for loops. To \emph{lift} a reduced
path, start with a labeling of its first vertex and perform its
move types in order.

\section{Proof of the main theorem}\label{sec:bound}

\subsection{Proof outline}\label{sec:proof-outline}

Figure~\ref{fig:blocks} illustrates the two reductions on the example
from the introduction. We first retain only the shared variables,
in their order on each side. This gives a \emph{permutation equation},
in which each side lists the same variables exactly once and there are
no constants. We handle separately the cases where at most one head
can ever be extended.

\begin{lemma}\label{lem:normalize}
For regular equations $E,F$ of combined size $n$, one can in $O(n^2)$
time either decide $E\Rightarrow^* F$ or reduce the question to
length-preserving reachability between two permutation equations on
the same variables, each with distinct heads. The combined size does
not increase.
\end{lemma}
We prove Lemma~\ref{lem:normalize} in Section~\ref{subsec:blocks}.
The two orders in a permutation equation need not form an irreducible
pair. The next reduction isolates the part where the moves take place.

\begin{lemma}\label{lem:prefix}
For two permutation equations as in Lemma~\ref{lem:normalize}, one can
in $O(n^2)$ time either decide reachability or reduce it to a single
labeled right Rauzy class test on $d\le n$ letters. Conversely, the
labeled class test reduces in linear time to length-preserving
reachability on permutation equations.
\end{lemma}
Section~\ref{subsec:prefix} proves Lemma~\ref{lem:prefix}.
Section~\ref{subsec:algorithm} proves Theorem~\ref{thm:rauzy},
which supplies the class test.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:normalize} and, if necessary,
Lemma~\ref{lem:prefix}. If neither step decides the instance,
Theorem~\ref{thm:rauzy} decides the resulting test in $O(d^3)$ time
and $O(d^2)$ space. The reductions use at most $O(n^2)$ time and space.
Since $d\le n$, the total bounds are $O(n^3)$ time and $O(n^2)$ space.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},
 state/.style={draw=deepblue!55,rounded corners=2pt,fill=deepblue!4,
   minimum width=2.05cm,minimum height=0.66cm},
 lab/.style={anchor=east,font=\small\itshape}]
\node[lab] at (-1.25,0) {Right side};
\node[lab] at (-1.25,-1.43) {Shared variables};
\node[lab] at (-1.25,-3.05) {Reversed rows};
\foreach \xx/\ww in {0/{\textcolor{deepblue}{Ycd}ZX},3/{\textcolor{deepblue}{cd}Z\textcolor{deepblue}{Y}X},6/{\textcolor{deepblue}{d}Z\textcolor{deepblue}{Yc}X},9/{Z\textcolor{deepblue}{Ycd}X}}{
 \node[state] at (\xx,0) {$\ww$};}
\foreach \xx in {0,3,6}{\draw[->] (\xx+1.08,0)--(\xx+1.92,0);}
\node at (4.5,0.67) {Left side fixed at \(XaYbZ\)};
\node (u) at (0,-1.43) {$\pair{XYZ}{YZX}$};
\node (v) at (9,-1.43) {$\pair{XYZ}{ZYX}$};
\node (r) at (0,-3.05) {$\pair{ZYX}{XZY}$};
\node (s) at (9,-3.05) {$\pair{ZYX}{XYZ}$};
\foreach \xx in {0,9}{
 \draw[->,deepgreen] (\xx,-.40)--(\xx,-.90);
 \draw[->,deepgreen] (\xx,-1.97)--(\xx,-2.52);}
\draw[->] (u) -- node[above] {one extension of \(X\)} (v);
\draw[->] (r) -- node[above] {one top move \(\Rt\)} (s);
\end{tikzpicture}
\caption{Three extensions move the block $Ycd$ on the right.
Keeping only shared variables gives one extension. The resulting rows
form an irreducible pair, so reversing them gives one right Rauzy move.
The vertical arrows are the two reductions.}\label{fig:blocks}
\end{figure}

\subsection{Reduction to permutation equations}\label{subsec:blocks}

We prove Lemma~\ref{lem:normalize} by adapting the block decomposition
of Day and Manea~\cite[Section 4]{DM}. Li~\cite[Lemmas 3 and 4]{Li}
similarly groups symbols into packets to shorten a given path between
quadratic equations. Here we compare the blocks of two independently
given equations to decide whether a path exists.

We first identify the moves that can occur on a length-preserving path.
An extension of $x$ in $(U,V)$ changes the size by $|UV|_x-2$.
Erasures and cancellations strictly decrease it. Thus, on regular
equations the length-preserving moves are precisely the shared extensions.
We recall the rotation argument of~\cite[Lemma 10]{Y}.

\begin{lemma}\label{lem:rotation}
A shared extension preserves the number of occurrences of every symbol
on each side. It can be undone by shared extensions.
\end{lemma}
\begin{proof}
Up to exchanging the sides, the move rotates an $x$-free prefix as follows.
\begin{equation}\label{eq:rotation}
 (xA,s_1s_2\cdots s_m xB)
       \longmapsto (xA,s_2\cdots s_m s_1 xB),\qquad m\ge 1.
\end{equation}
Another $m-1$ extensions of $x$ restore the original equation.
\end{proof}

For regular $E$, if $E\Rightarrow^* F$, Lemma~\ref{lem:rotation}
gives $F\Rightarrow^* E$. Conversely, suppose $E\to^*F\to^*E$.
Every move preserves regularity. In particular, in each row $U$ an
extension $x\mapsto yx$ changes only the count of $y$, by $|U|_x-1\le0$.
Since the size never increases, it is constant on the closed walk.
The two components of Section~\ref{subsec:paths} therefore coincide,
as in the regular case of~\cite[Theorem 11(1)]{Y}.
In the rest of Section~\ref{sec:bound} we
consider only length-preserving moves.

\paragraph{The two heads.}
Compare the count of each symbol on each side of $E$ and $F$.
By Lemma~\ref{lem:rotation} a mismatch rules out a path. Let $S$ be the
common set of shared variables. Call an equation \emph{ready} if both
heads exist and are distinct members of $S$. For an equation that is
not ready, there are three cases.
\begin{enumerate}
\item If one side is empty, the heads coincide, or neither head belongs
to $S$, no shared extension is possible. Reversibility makes this
vertex isolated, so equality decides the question.
\item Suppose just one head belongs to $S$. Write its row as $xA$
and the other as $WxB$. If $W$ contains no member of $S$, the only
possible move rotates $W$. The other input must have $xA$ on the
same side and $W'xB$ on the opposite side for a cyclic shift $W'$
of $W$. This suffices, as in $XY=abXY$ and $XY=baXY$.
\item In the remaining case write the rows as $xA$ and $\alpha y\beta xB$,
where $y$ is the first member of $S$ in the latter row and $\alpha$
is nonempty. Extending $x$ exactly $|\alpha|$ times changes the latter
row to $y\beta\alpha xB$, making the equation ready.
\end{enumerate}
In (1) and (2) the test decides the instance for either endpoint.
Otherwise we may replace each endpoint independently by its ready form.

\paragraph{Blocks and first returns.}
In each row of a ready equation, split just before every occurrence of
a shared variable. Write $xL_x$ and $xR_x$ for the blocks beginning at
$x$ in the first and second rows, respectively. Each of $L_x,R_x$ is
a possibly empty word containing no member of $S$. A row can be
recovered from these words and its order of shared variables.
In Figure~\ref{fig:blocks} the block beginning with $Y$ on the right is $Ycd$.
A \emph{first return} is a nonempty path of length-preserving moves
between ready equations with no ready internal vertex. The path in
the figure is a first return, since the intermediate right sides
begin with $c$ and $d$.

\begin{lemma}\label{lem:blocks}
A first return preserves $L_x,R_x$ for every $x\in S$ and projects
to one extension on the two orders of shared variables. Conversely,
each such extension lifts to a first return.
\end{lemma}
\begin{proof}
Suppose the first row starts with $x$ and the second with $y$.
Extending $x$ moves $y$ to just before the second occurrence of $x$.
As long as a letter of $R_y$ remains at the head, the only possible
shared extension is that of $x$. These moves transfer $R_y$ in order to
immediately after the transferred $y$. The next head is the next
shared variable of the old second row, or $y$ itself if the moved
block was immediately followed by $x$. This is the first return.
The same argument applies to an extension of $y$.
Thus each choice on the two rows of variables lifts to a complete
block move, and a path with two ready endpoints splits into such moves.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:normalize}]
The tests on the heads either decide the instance or replace the
endpoints by ready equations in their respective components.
Compare the words $L_x,R_x$ in these two equations for each $x$.
Reject if any comparison fails. Otherwise retain only the shared
variables, in order on each side. Any path projects by
Lemma~\ref{lem:blocks}. Conversely, lifting a path on the retained rows
preserves the compared words and so reconstructs the prescribed target
exactly. This also covers an empty path.
The operations take $O(n^2)$ time even if we compare all cyclic shifts
directly and scan each input once for every symbol.
\end{proof}

\subsection{The first common prefix set}\label{subsec:prefix}

\begin{proof}[Proof of Lemma~\ref{lem:prefix}]
The \emph{prefix set} at $j$ is the set of letters in the first $j$
positions of a row. In the first equation let $d$ be the least
positive $j$ for which the two prefix sets agree. This first common
prefix set will be the alphabet of the labeled pair. Its size
$d$ is at least two since the heads differ.

Suppose the head $x$ of the first row occurs in position $i$ of the
second. Before and after a rotation of the prefix preceding this $x$,
the prefix sets differ at every $j<i$ since only the first prefix
contains $x$. For $j\ge i$ each prefix set and each suffix after $j$
is unchanged. Thus $d$, the common set at $d$, and the two suffixes
after $d$ are invariant. Compare them in the two inputs. Every move
on the prefixes of length $d$ extends with both suffixes unchanged.
Conversely, every move on the full rows is confined to these prefixes,
since the opposite occurrence of either head is among their letters.

\Needspace{7\baselineskip}
The two prefixes form an irreducible pair. Reversing both rows preserves
irreducibility, since the new prefix set of size $j$ is the complement
of the old prefix set of size $d-j$. An extension
$(xA,yUxV)\mapsto(xA,UyxV)$ on the prefixes becomes
\[
       \pair{\rev A x}{\rev V x\rev U y}
          \ \xrightarrow{\ \Rt\ }\ 
       \pair{\rev A x}{\rev V xy\rev U}.
\]
The other choice gives $\Rb$. Conversely, reversing any irreducible
pair and reading its letters as variables turns each right move into
a shared extension. The prefix sets still agree for the first time
at $d$, so the pair remains irreducible. By Lemma~\ref{lem:rotation} each move can
also be undone by right moves. Thus the two reachability tests are
equivalent, with the names of the letters fixed.

For the forward reduction, maintain the difference of the two prefix
counts for each letter and check for a zero array at each position.
This takes $O(n^2)$ time. Reversing the rows takes linear time.
\end{proof}

\section{Structure of labeled Rauzy classes}\label{sec:classes}

We now prove Theorem~\ref{thm:rauzy}. To compare two labeled pairs
$P,Q$ on the same alphabet, we first ask what a path from $[P]$ to
$[Q]$ tells us about the labels at its endpoint.

\begin{lemma}\label{lem:lift}
A reduced path from $[P]$ to $[Q]$ lifts uniquely from each labeling
of $[P]$. For any labeled class $\mathcal C$ over this reduced class,
lifting the path maps the labelings of $[P]$ in $\mathcal C$ bijectively
onto the labelings of $[Q]$ in $\mathcal C$.
\end{lemma}
\begin{proof}
Each move commutes with simultaneous relabeling. Its type specifies
a unique successor of every labeled pair. Each step is invertible
by a rotation in the opposite direction, which can also be performed
by forward moves within the same class. Composing the steps proves
both assertions.
\end{proof}

Suppose a reduced path from $[P]$ to $[Q]$ exists. By
Lemma~\ref{lem:lift}, its lift from $P$ ends at a labeling $P'$ of
$[Q]$, as in Figure~\ref{fig:lift}. There is a unique permutation $\rho$ with
$Q=\rho P'$. Since right moves are reversible, $P$ reaches $Q$ if
and only if $P'$ reaches $\rho P'$. It remains to decide which
relabelings can be realized by paths.

The proof has three parts. First, we pass to standard pairs, remove
fixed letters and settle two exceptional families
(Sections~\ref{subsec:standard}--\ref{subsec:exception}).
Next we identify the reduced class and count the reachable labelings
over each vertex (Sections~\ref{subsec:kernel} and~\ref{subsec:classify}).
Finally a determinant distinguishes the labelings when the count alone
does not decide membership (Sections~\ref{subsec:sign}
and~\ref{subsec:algorithm}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,vertex/.style={draw=deepblue,
   rounded corners=2pt,minimum height=.72cm,minimum width=1.25cm,
   fill=deepblue!4,inner sep=4pt}]
\node[anchor=east] at (-1,0) {Labeled pairs};
\node[anchor=east] at (-1,-1.9) {Reduced vertices};
\node[vertex] (p) at (0,0) {$P$};
\node[vertex] (u) at (5.35,0) {$P'$};
\node[vertex] (q) at (10,0) {$Q=\rho P'$};
\node[vertex] (pp) at (0,-1.9) {$[P]$};
\node[vertex] (qq) at (7.5,-1.9) {$[P']=[Q]$};
\draw[->] (p)--node[above] {lifted path} (u);
\draw[->,deepgreen,thick] (u)--node[above] {path?} (q);
\draw[->] (pp)--node[above] {reduced path} (qq);
\draw[->,dashed] (p)--(pp);
\draw[->,dashed] (u)--(qq.north west);
\draw[->,dashed] (q)--(qq.north east);
\end{tikzpicture}
\caption{The dashed arrows forget the labels. The two pairs $P'$ and
$Q$ project to the same vertex. A path from $P'$ to $Q$, if it exists,
projects to a closed walk at $[Q]$.}\label{fig:lift}
\end{figure}

\subsection{Standard pairs and a permutation of the labels}\label{subsec:standard}

We now work entirely with irreducible labeled pairs. For a pair $P=(A,B)$
put
\[
      x=A_1,\qquad z=B_1,\qquad a=A_d,\qquad b=B_d.
\]
The first letters $x,z$ never change under right moves. A pair is
\emph{standard} if $a=z$ and $b=x$. Thus a standard pair has the form
$(xUz,zVx)$, where $U,V$ are its \emph{interior words}. Every pair of
this form is irreducible.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:standard}
One can find a standard pair in the labeled class of $P$ in $O(d^2)$
time.
\end{lemma}
\begin{proof}
Let $i$ be the position of $b$ in $A$ and $j$ the position of $a$ in $B$.
If $j=1$, rotate the suffix of $B$ after $a$ until $x$ is last.
This gives a standard pair by a power of $\Rt$. The case $i=1$ is
symmetric.

Suppose $i,j>1$. If some letter after $a$ in $B$ occurs before $b$ in
$A$, rotate it to the end of $B$. This decreases $i$ and leaves $j$
unchanged. The symmetric choice decreases $j$ and leaves $i$ unchanged.
If neither choice exists, the suffix of $A$ starting at $b$ and the
suffix of $B$ starting at $a$ contain exactly the same letters.
Their complements would violate irreducibility. Thus $O(d)$ rotations
suffice. Each search and rotation takes $O(d)$ time using the two
position arrays.
\end{proof}

To compare labelings we need information that is independent of the
chosen path to a standard pair. We use the following permutation,
denoted by $\sigma_P$ in~\cite[Definition 2.7]{Fi}.
Write $s_A(c)$ and $s_B(c)$ for the successors of a letter in the two
rows, with a common end symbol $\infty$ after the last letter of each.
Define the permutation $T=T_P$ of $\A$ by
\begin{equation}\label{eq:T}
   T(z)=x,\qquad
   T(s_B(c))=s_A(c)\quad(c\notin\{a,b\}),\qquad
   T(s_B(a))=s_A(b).
\end{equation}
Indeed, the arguments list $z$ and all the noninitial letters of $B$,
and the values list $x$ and all the noninitial letters of $A$.

\begin{lemma}\label{lem:T}
The permutation $T$ is invariant under right moves. For a simultaneous
relabeling $\rho$ one has $T_{\rho P}=\rho T_P\rho^{-1}$.
\end{lemma}
\begin{proof}
In~\eqref{eq:rauzy}, assume $W$ is nonempty, with first letter $c$ and
last letter $e$. Before the move the two affected arguments satisfy
$T(c)=s_A(b)$ and $T(b)=s_A(e)$. After it, $c$ follows $b$ and the
last letter of the lower row is $e$, giving the same two values.
An empty $W$ gives a loop. Interchanging the rows in~\eqref{eq:T}
inverts $T$, proving the assertion for $\Rb$. The relabeling identity
follows from the same formula.
\end{proof}
Call the cycle $C_*$ containing $x,z$ \emph{distinguished}. Call all
other cycles \emph{ordinary}. The \emph{profile} consists of the
distinguished part $|C_*|-1$ and one part $|C|$ for each ordinary cycle
$C$, counted with multiplicity. The distinguished part is recorded
separately, even if an ordinary cycle has the same part size.

For instance, in the pair $P$ of~\eqref{eq:seven}, $x=b=1$ and $z=a=7$.
The first and last rules of~\eqref{eq:T} give $T(7)=1$ and $T(3)=2$.
The middle rule with $c=5$ gives $T(4)=6$. In full,
\[
                T_P=(1\ 5\ 3\ 2\ 7)(4\ 6).
\]
The distinguished part is $5-1=4$ and the ordinary part is $2$.
The transposition $(4\ 6)$ commutes with $T_P$, so $T_Q=T_P$ by
Lemma~\ref{lem:T}. Even this permutation does not yet separate $P$ and $Q$.

\subsection{Deleting fixed letters}\label{subsec:delete}

We use Fickenscher's characterization of paths between standard pairs.
An \emph{inner switch} chooses two interior letters $p,t$ with $p$
before $t$ in both rows. In each interior word it makes the replacement
\begin{equation}\label{eq:switch}
                LpMtN\longmapsto MtLpN,
\end{equation}
where $L,M,N$ are taken separately in each row. The reverse switch
uses $t,p$.

\begin{theorem}[Fickenscher {\cite[Proposition 5.1]{Fi}}]\label{thm:switch}
Two standard labeled pairs are in the same right Rauzy class if and
only if they are connected by inner switches.
\end{theorem}

The formula in~\eqref{eq:switch} is also given in
\cite[Definition 2.9]{Fi2}. It lets us delete all fixed points of $T$
without losing the ability to reconstruct the required labels.
For a standard pair $P$, put $D_P=\Fix(T_P)$ and call the result of
deleting the letters of $D_P$ from both rows its \emph{core} $P^\circ$.
The endpoints $x,z$ are never deleted because $T(z)=x\ne z$.

\begin{lemma}\label{lem:delete}
For standard pairs $P,Q$ on the same alphabet with the same ordered
first letters, the following hold.
\begin{enumerate}
\item The permutation $T_{P^\circ}$ is the restriction of $T_P$ to the
remaining letters.
\item The pairs $P,Q$ belong to the same labeled class if and only if
$D_P=D_Q$ and $P^\circ,Q^\circ$ belong to the same labeled class.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Characterization of fixed letters.}
In the two interior words use a common initial marker $\#$ and keep
the terminal letters $z,x$, respectively. In~\eqref{eq:T} the successor
of $\#$ in the lower word maps to its successor in the upper word.
The same holds for each interior letter. The remaining arrow is
$z\mapsto x$. Thus $h$ is fixed precisely when it is an interior
letter with the same predecessor $k$ in both words, allowing $k=\#$.
Deleting $h$ makes the old successors of $h$ the new successors of
$k$. This removes exactly the arrow $h\mapsto h$ from $T$.
Iterating proves (1).

\emph{Projecting switches.}
If $P$ reaches $Q$, Lemma~\ref{lem:T} gives $D_P=D_Q$.
It suffices to compare two pairs after deletion of one common fixed
letter $h$. By Lemma~\ref{lem:T} and Theorem~\ref{thm:switch}, $h$
stays fixed along every switch sequence. A switch avoiding $h$
projects to the same switch. If a switch uses $h$, replace it by
its common predecessor $k$ after deletion. The two possibilities in
each row are
\[
\begin{array}{c@{\quad\longmapsto\quad}l@{\qquad}c@{\quad\longmapsto\quad}l}
\multicolumn{2}{c}{\text{before deletion}} &
\multicolumn{2}{c}{\text{after deletion}}\\
LkhMtN & MtLkhN & LkMtN & MtLkN\\
LpMkhN & MkhLpN & LpMkN & MkLpN .
\end{array}
\]
There are two boundary cases. If $h$ comes first and $k=\#$,
deleting $h$ from $hMtN\mapsto MthN$ gives the identity. If $h$
is chosen second and $k=p$, the same holds for $LphN\mapsto hLpN$.

\emph{Lifting switches.}
Conversely, one can put $h$ first in both interiors by switching its
predecessor with $h$, unless it is already first. This operation leaves
both deleted words unchanged. Start in this position and perform each
switch of the deleted pair on the same two letters in the full pair.
After each switch $h$ is still fixed, so it can be returned to the
front as above. At the end the full pair is the target with $h$ placed
first. Reverse the target's initial switch if needed. Iterating gives
the assertion for all fixed letters.
\end{proof}

\subsection{Two exceptional forms}\label{subsec:exception}

In this subsection $d$ is the size of the alphabet after deletion.
A core of size two is determined by its first letters. Size three is
impossible since the only interior letter would be fixed. For $d\ge4$
consider
\begin{align}
   &\pair{xUz}{z\rev U x},                                      \label{eq:reverse}\\[2pt]
   &\pair{xWhz}{z\rev W h x},\qquad |W|\ge 2.                    \label{eq:marked}
\end{align}
In the second form $h$ is a single letter. Shorter $W$ would leave a
fixed interior letter.

\begin{lemma}\label{lem:exception}
A standard core of form~\eqref{eq:reverse} is the only standard pair
in its labeled class. For a standard core of form~\eqref{eq:marked},
the standard pairs in its labeled class have the same form and first
letters, with upper interior word a cyclic shift of $Wh$.
\end{lemma}
\begin{proof}
For~\eqref{eq:reverse} no two interior letters occur in the same order
in both rows. For~\eqref{eq:marked} the only switches use $(p,h)$ with
$W=LpM$. The two new interiors are
\[
                 MhLp,\qquad \rev L h\rev M p .
\]
They again have form~\eqref{eq:marked}, now with final interior letter
$p$. Every nontrivial cyclic shift of $Wh$ arises by choosing its new
last letter. Apply Theorem~\ref{thm:switch}.
\end{proof}

Both forms are preserved by simultaneous relabeling. A reduced path
between standard vertices lifts to a path with standard endpoints by
Lemma~\ref{lem:lift}. Thus Lemma~\ref{lem:exception} detects either
exceptional family from \emph{any} standard representative of its
reduced class. From now on we need only compare cores of size at least
four outside~\eqref{eq:reverse} and~\eqref{eq:marked}.

\subsection{The intersection matrix and its kernel}\label{subsec:kernel}

A path between standard cores may pass through nonstandard pairs.
We therefore define the matrix below and the determinant of
Section~\ref{subsec:sign} for every irreducible pair on $d$ letters.
We order the coordinates by the common order of the input letters.

For a pair $P=(A,B)$, write $i<_A j$ if $i$ precedes $j$ in $A$.
Define an alternating matrix indexed by the letters by
\[
             \Omega_{ij}=[i<_A j]-[i<_B j],
\]
where brackets denote indicator functions. Write
$\Omega(u,v)=u^{\mathsf T}\Omega v$. Its kernel is the set of vectors
$v$ with $\Omega(u,v)=0$ for all $u$. We use the following form of
Veech's description of the kernel~\cite[Section 3.1.8]{FU} and give
the argument over arbitrary fields.

For each ordinary cycle $C$ of $T_P$, let $H_C$ be its indicator
function on $\A$. Extend it to the end symbol by
$H_C(\infty)=H_C(s_A(b))$, and put
\begin{equation}\label{eq:kernel}
               f_C(i)=H_C(s_A(i))-H_C(i).
\end{equation}

\begin{lemma}\label{lem:kernel}
Over any field, the vectors $f_C$ for the ordinary cycles are a basis
of $\ker\Omega$. In particular, if there are $r$ such cycles then
$d-r$ is even, and the number of even parts in the profile is even.
\end{lemma}
\begin{proof}
The $i$th entry of $\Omega v$ is the difference of the sums of $v$
strictly after $i$ in the two rows. Thus $\Omega v=0$ precisely when
the sums strictly before $i$ agree for each $i$. Write $\eta(i)$ for
this common sum and $\eta(\infty)$ for the total. Then
\[
 \eta(x)=\eta(z)=0,\qquad \eta(s_A(i))=\eta(s_B(i))=\eta(i)+v_i.
\]
In particular $\eta(s_A(b))=\eta(\infty)=\eta(s_B(a))$. By~\eqref{eq:T},
$\eta$ is constant on the cycles of $T$ and vanishes on $C_*$.

Conversely, take arbitrary constants on the ordinary cycles, set $\eta=0$
on $C_*$ and $\eta(\infty)=\eta(s_A(b))$. By~\eqref{eq:T},
$\eta(s_A(i))=\eta(s_B(i))$ for every $i$, including $a,b$.
Setting $v_i=\eta(s_A(i))-\eta(i)$ recovers $\eta$ as the two systems of
prefix sums by telescoping. Under this bijection the indicators
$H_C$ give the claimed basis. The rank $d-r$ of an alternating form is even.
The $r+1$ profile parts sum to $d-1$, so an even number of them are even.
\end{proof}

Set $2g=d-r$. The form induced by $\Omega$ on the quotient by its
kernel is nondegenerate. We use vectors $u_1,v_1,\ldots,u_g,v_g$
whose images form a \emph{symplectic basis} of the quotient. In other
words, these images are a basis and
\[
    \Omega(u_i,v_j)=\delta_{ij},\qquad
    \Omega(u_i,u_j)=\Omega(v_i,v_j)=0 .
\]
Section~\ref{subsec:algorithm} constructs such vectors by elimination.

\subsection{The reduced class and the number of labelings}\label{subsec:classify}

\paragraph{Recognizing the reduced class.}
The profile of $T$ determines which additional invariant is needed.
For a prime $p$ write $\F_p$ for the field with $p$ elements.
When all profile parts are odd, use $\Omega$ over $\F_2$ and the
quadratic form of~\cite[Definition 2.15]{Fi},
\begin{equation}\label{eq:q}
        q(t)=\sum_{i\in\A} t_i+
                  \sum_{i<j}\Omega_{ij}t_it_j .
\end{equation}
Here $<$ is the fixed coordinate order. The polar form
$q(u+v)-q(u)-q(v)$ equals $\Omega(u,v)$, and $q$ vanishes on
$\ker\Omega$ precisely when all profile parts are odd
\cite[Proposition 3.15]{Del}. In this case $q$ induces a quadratic
form on the quotient. Its Arf invariant is called the \emph{spin parity}
\cite[Definition 3.16]{Del}. In the basis above, now taken over $\F_2$,
it is
\[
              \operatorname{spin}(P)=
                 \sum_{i=1}^g q(u_i)q(v_i)\in\F_2 .
\]

\begin{theorem}[Reduced classification, adapted from {\cite[Theorems 3.19 and 3.21]{Del}}]\label{thm:reduced}
Two standard cores of size at least four outside
\eqref{eq:reverse} and~\eqref{eq:marked} belong to the same reduced
right Rauzy class if and only if their profiles agree, including the
distinguished part, and their spin parities agree when all parts are odd.
\end{theorem}

\paragraph{Translation of the classification.}
We use Delecroix's terminology~\cite[Corollary 3.20 and Section 3.4.2]{Del}
to explain the test above. A part of size $m$ represents a singularity
of degree $m-1$ with $m$ outgoing horizontal rays (separatrices).
Each ray carries one label except the ray from the left endpoint along
the interval, which carries both $x$ and $z$~\cite[Section 2.2]{Aut}.
Thus the distinguished part has size $s=|C_*|-1$ and each ordinary
part has size $|C|$.

The profile specifies a stratum of translation surfaces of genus
$g=(d-r)/2$~\cite[Section 3.1.1]{FU}, with $r$ the number of ordinary
cycles as in Lemma~\ref{lem:kernel}. The reduced right class is determined
by the connected component of this stratum containing the surface and
by the distinguished part of the profile.
Outside the hyperelliptic components, the Kontsevich--Zorich--Boissy
classification requires only the profile and, when all parts are odd,
the spin parity. Marking regular points (degree zero) preserves the
list of components. Only the left endpoint can remain marked in a core,
since we deleted all ordinary parts of size one.

The hyperelliptic representatives of~\cite[Section 3.7, equations (3)
and (4)]{BL} are precisely~\eqref{eq:reverse} without a mark and
\eqref{eq:marked} with the left endpoint marked, up to renaming.
In~\eqref{eq:marked}, $T(x)=z$ gives $s=1$. Lemma~\ref{lem:exception}
detects both families from any standard core in their reduced classes.
These families cover genus two. In genus one all parts have size one,
leaving a core of size two.

\paragraph{Counting the possible labelings.}
Fix $P$. Let $\mathcal H$ be the group of permutations of $\A$ that
fix $x,z$ and commute with $T_P$. Each fixes $C_*$ pointwise. For
each $m$, we may permute the $n_m$ ordinary cycles of length $m$ and
rotate each independently. Thus $|\mathcal H|=M=\prod_{m\ge1}m^{n_m}n_m!$.
Let $G(P)$ consist of the permutations $\rho$ for which $P$ reaches
$\rho P$. This is a group since moves are reversible and commute with
relabeling. It lies in $\mathcal H$ by Lemma~\ref{lem:T} and the invariance of $x,z$.

\begin{theorem}[Boissy {\cite[Theorem 1.1]{Bo}}]\label{thm:count}
For a standard core $P$ of size at least four outside
\eqref{eq:reverse} and~\eqref{eq:marked},
\[
    |G(P)|=
    \begin{cases}
       M,    &\text{if every ordinary cycle has odd length},\\
       M/2,  &\text{if some ordinary cycle has even length}.
    \end{cases}
\]
\end{theorem}

Each labeling of $[P]$ in the class of $P$ has the form $\rho P$
for a unique $\rho\in G(P)$. By Lemma~\ref{lem:lift}, each vertex of
the corresponding reduced class has equally many labelings in the
class of $P$. Thus $|G(P)|$ is the ratio of the labeled and reduced
class sizes. Let $N_m$ count
all parts of size $m$, including the distinguished part of size $s$.
Then $N_s=n_s+1$ and $N_m=n_m$ for $m\ne s$. Boissy's formula gives
\[
   |G(P)|=\epsilon\,\frac{\prod_{m\ge1}m^{N_m}N_m!}{sN_s}
          =\epsilon\prod_{m\ge1}m^{n_m}n_m!=\epsilon M .
\]
For the nonhyperelliptic components considered here, $\epsilon=1$
if all degrees are even and $\epsilon=1/2$ otherwise. An odd degree
corresponds to an even part. By Lemma~\ref{lem:kernel} the number
of even parts is even, so the distinguished part cannot be the only one.

\subsection{A determinant for comparing labelings}\label{subsec:sign}

If $|G(P)|=M$, every relabeling in $\mathcal H$ can be realized.
If $|G(P)|=M/2$, we must identify which half can be realized. For
$\rho\in\mathcal H$ let $\bar\rho$ be the permutation it induces on
the ordinary cycles. Consider the homomorphism
\[
      \chi\colon\mathcal H\longrightarrow\{1,-1\},\qquad
      \chi(\rho)=\sgn(\rho)\sgn(\bar\rho).
\]
This is the sign in Boissy's description of the automorphism group
\cite[Theorem 3.2]{Aut}. A one-step rotation of an ordinary $m$-cycle
has sign $(-1)^{m-1}$ under $\chi$. Exchanging two ordinary $m$-cycles
in matching cyclic order has sign $(-1)^{m+1}$. These permutations
generate $\mathcal H$.

In Figure~\ref{fig:lift}, suppose that the first letters and the
permutations $T$ of $P$ and $Q$ agree. The lift preserves these data,
so $Q=\rho P'$ implies $\rho\in\mathcal H$. Although the permutation
$\rho$ can depend on the lifted path, we can recover $\chi(\rho)$
from $P$ and $Q$ alone.
The determinant of a permutation matrix suggests how to obtain the
two signs. The rows will be indexed by letters. The first $r$ columns
will be indexed by ordinary cycles. We complete these columns to a basis
so that the choice of the remaining columns does not affect the result.

\paragraph{Definition of the sign.}
We use $\F_3$, the smallest field in which $1$ and $-1$ are distinct.
Over $\F_2$ every invertible matrix has determinant one. Order the ordinary
cycles $C_1,\ldots,C_r$ by their least letters. Using the vectors
of~\eqref{eq:kernel} and the symplectic basis of
Section~\ref{subsec:kernel}, put
\begin{equation}\label{eq:J}
   J(P)=\det[\,f_{C_1},\ldots,f_{C_r},u_1,v_1,\ldots,u_g,v_g\,]
                     \ \in\ \F_3^\times=\{1,-1\}.
\end{equation}
Here all vectors are columns. Changing the representatives of the
quotient basis adds combinations of the first $r$ columns to the last
$2g$ columns. A symplectic change of basis on the quotient has
determinant one. Indeed, if $K$ is the matrix of the form in a
symplectic basis and $S^{\mathsf T}KS=K$, the Pfaffian identity
$\operatorname{Pf}(S^{\mathsf T}KS)=\det(S)\operatorname{Pf}(K)$
gives $\det S=1$ since $\operatorname{Pf}(K)=1$ in the paired order.
Thus $J(P)$ is well defined.

\paragraph{Effect of a right move.}
For a move from $P$ to $P'$ with winner $w$ and loser $\ell$, write
$S_{w,\ell}=I+e_w e_\ell^{\mathsf T}$, where $e_i$ is the coordinate
vector of letter $i$. We use a prime for the kernel vectors of $P'$.
The two pairs have the same ordered cycles by Lemma~\ref{lem:T}.

\begin{lemma}\label{lem:transport}
For each right move as above,
\[
  \Omega_{P'}=S_{w,\ell}^{\mathsf T}\Omega_P S_{w,\ell},\qquad
  f'_C=S_{w,\ell}^{-1}f_C,\qquad J(P')=J(P),
\]
where the middle identity holds for each ordinary cycle $C$.
\end{lemma}
\begin{proof}
For a top win in~\eqref{eq:rauzy} only the order of $b$ relative to
letters of $W$ changes. For $i\ne b$ the change in entry $(i,b)$ is
one if $i$ belongs to $W$ and zero otherwise. This equals
$(\Omega_P)_{i,a}$. Adding column $a$ to column $b$ and row $a$ to
row $b$ gives the first formula. Interchanging the rows negates
$\Omega$, giving the same congruence for a bottom win.

The values of $H_C$ on the alphabet stay fixed by Lemma~\ref{lem:T}.
By the proof of Lemma~\ref{lem:kernel} we can compute~\eqref{eq:kernel}
in the winning row, whose order is unchanged. Thus only the coordinate
indexed by the winner $w$ can change.
In the new losing row the successor of $w$ is $\ell$, so
$H'_C(\infty)=H_C(\ell)$. The old value at infinity was
$H_C(\ell)+f_C(\ell)$ since $\ell$ was last. Thus the winner's
coordinate decreases by $f_C(\ell)$, exactly the action of $S_{w,\ell}^{-1}$.
Finally $S_{w,\ell}^{-1}$ transports the symplectic pairs for $\Omega_P$ to
symplectic pairs for $\Omega_{P'}$. It has determinant one and the
cycle order is unchanged, proving invariance of $J$.
\end{proof}

\paragraph{Effect of a relabeling.}
A relabeling permutes the coordinate rows and can also change the
order of the kernel columns. These two permutations give precisely
the two factors of $\chi$.

\begin{lemma}\label{lem:sign}
For every $\rho\in\mathcal H$ one has $J(\rho P)=\chi(\rho)J(P)$.
If some ordinary cycle has even length, $\chi$ is onto $\{1,-1\}$.
\end{lemma}
\begin{proof}
The permutation matrix of $\rho$ transports the kernel vector for $C$
to the vector for $\rho C$ and transports a symplectic basis to one
for $\rho P$. This contributes the determinant $\sgn(\rho)$. Restoring
the prescribed order of the first $r$ columns contributes
$\sgn(\bar\rho)$. A rotation by one step on an even ordinary cycle
fixes every cycle as a set and has sign $-1$ on the alphabet.
\end{proof}

\begin{example}\label{ex:sign}
Let $P,Q$ be the two seven-letter pairs in~\eqref{eq:seven}. Both
are standard, and
\[
             T_P=T_Q=(1\ 5\ 3\ 2\ 7)(4\ 6).
\]
The permutation $(4\ 6)$ carrying $P$ to $Q$ rotates the only ordinary
cycle. Its sign on the cycles is $+1$ and its sign on the letters is
$-1$. Hence $J(Q)=-J(P)$, which rules out a path by
Lemma~\ref{lem:transport}. In increasing coordinate order the kernel
column for $P$ is $(0,0,1,-1,1,-1,0)^{\mathsf T}$ and the two
determinants are $+1$ and $-1$, respectively. For a comparison across
different reduced vertices, apply $\Rt$ to both pairs. Their new lower
rows are $7136254$ and $7134256$. Starting from $P$, one reaches
$\Rt P$ in one step, whereas $\Rt Q$ is still excluded by its sign.
\end{example}

\Needspace{12\baselineskip}
\subsection{Testing membership in a labeled class}\label{subsec:algorithm}

We have all the ingredients for the comparison. The parity of the
ordinary cycle lengths tells us which of the two finite fields to use.

\begin{proposition}\label{prop:test}
Let $P,Q$ be standard cores on the same alphabet of size at least four
outside the two exceptional forms. They belong to the same labeled right Rauzy class
if and only if the following conditions hold.
\begin{enumerate}
\item Their ordered first letters $x,z$ agree, and $T_P=T_Q$ as
permutations of the given alphabet.
\item If every ordinary cycle has odd length, their spin parities agree.
If an ordinary cycle has even length, $J(P)=J(Q)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Necessity follows from Lemma~\ref{lem:T}, Theorem~\ref{thm:reduced}
and Lemma~\ref{lem:transport}. To prove sufficiency we first find a
path at the level of reduced vertices and then account for the
labels at its endpoint.

\emph{The reduced path.}
Condition (1) identifies the profiles and distinguished parts.
If all ordinary cycles are odd, the distinguished part must be
odd as well by Lemma~\ref{lem:kernel}, and (2) supplies equality
of spin parities. If some ordinary cycle is even, no spin comparison
is needed. Hence Theorem~\ref{thm:reduced} gives a reduced path in
both cases.

\emph{The endpoint of a lift.}
Lift this path from $P$ by Lemma~\ref{lem:lift}, as in
Figure~\ref{fig:lift}. Its endpoint $P'$ satisfies $Q=\rho P'$ for
a unique permutation $\rho$. Since $P'$ is a relabeling of $Q$,
it is a standard core outside the exceptional families. Its first
letters agree with those of $P$ and $Q$, so $\rho$ fixes them.
By Lemma~\ref{lem:T} and (1),
\[
        \rho T_{P'}\rho^{-1}=T_Q=T_P=T_{P'} .
\]
Thus $\rho\in\mathcal H$.

\emph{The remaining relabeling.}
If all ordinary cycles have odd length, $G(P')=\mathcal H$ by
Theorem~\ref{thm:count}. Otherwise Lemmas~\ref{lem:transport}
and~\ref{lem:sign} imply $G(P')\subseteq\ker\chi$. The kernel has
order $M/2$ because $\chi$ is onto. Theorem~\ref{thm:count} gives
$|G(P')|=M/2$, hence $G(P')=\ker\chi$. Now (2) gives
\[
              J(P')=J(P)=J(Q)=\chi(\rho)J(P').
\]
Since $J(P')\ne0$, we have $\rho\in G(P')$ in this case too. The
lifted path to $P'$ can therefore be followed by a path to $Q$.
\end{proof}

The proof uses a path to identify the required relabeling. Neither $P'$ nor $\rho$ is needed in the algorithm.

\begin{proof}[Proof of Theorem~\ref{thm:rauzy}]
We compare the two input pairs in three steps.
\begin{enumerate}
\item Reject different alphabets or different ordered first letters.
Find a standard representative of each pair by Lemma~\ref{lem:standard}.
Reject different fixed sets and otherwise delete all fixed letters
by Lemma~\ref{lem:delete}.
\item Accept cores of size two. If either core has one of the two
exceptional forms, require the same form for both. Compare the pairs
literally in~\eqref{eq:reverse} and compare the upper interior words up
to cyclic shift in~\eqref{eq:marked}, by Lemma~\ref{lem:exception}.
\item In all other cases apply Proposition~\ref{prop:test}. Compare
the two permutations $T$ and compute either the spin parity over
$\F_2$ or the determinant over $\F_3$.
\end{enumerate}

The first two steps take $O(d^2)$ time, including a direct comparison
of cyclic shifts. In the last step, computing $T$, ordering its cycles
and constructing $\Omega$ and the kernel columns take $O(d^2)$ time.
The integer $M$ in Theorem~\ref{thm:count} is used only in the proof.

\Needspace{8\baselineskip}
To compute the symplectic pairs, start with the coordinate vectors
and their Gram matrix, whose entries are their pairings under $\Omega$.
Choose a nonzero off-diagonal entry and scale the corresponding pair
$u,v$ so that $\Omega(u,v)=1$. Replace each remaining vector $w$ by
\[
                w+\Omega(v,w)u-\Omega(u,w)v .
\]
This makes $w$ orthogonal to both pivots. Updating all vectors takes
$O(d^2)$ operations. Each Gram entry takes constant time to update
since only multiples of the two pivots are added. When the remaining
Gram matrix is zero, the chosen pairs form a basis modulo the kernel.
Thus elimination and the evaluation of~\eqref{eq:q} or~\eqref{eq:J}
take $O(d^3)$ time and $O(d^2)$ words over either fixed field.
\end{proof}

\section{Extension to quadratic equations}\label{sec:extensions}

\subsection{Reachability by shared extensions}

Shared extensions can use a variable occurring twice on one side as
a prefix but never extend it. As in~\cite[Lemma 13]{Y}, we treat each
such variable as a constant.

\begin{corollary}\label{cor:shared}
For two quadratic equations of combined size $n$, reachability by
shared extensions is decidable in deterministic $O(n^3)$ time and
$O(n^2)$ space.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:rotation}, the counts of each symbol on each side
are invariant. Reject if the counts differ between the two inputs.
Replace each variable occurring twice on the same side by its own
fresh constant in both inputs. The replacement commutes
with~\eqref{eq:rotation} and is invertible on words with the prescribed
counts. Thus the resulting regular equations have exactly the
corresponding length-preserving paths. Apply Theorem~\ref{thm:main}.
\end{proof}

\subsection{Mutual reachability with a linear side}

Extending $X$ by $Y$ gives $(XX,YY)\Rightarrow(XYX,Y)$, although
neither variable is shared. When one side is linear, a closed walk
cannot use such a move.

\begin{corollary}\label{cor:mutual}
Let $E$ be a quadratic equation with a linear side and let $F$ be an
arbitrary equation. Whether $E$ and $F$ are mutually reachable by
unrestricted Nielsen moves is decidable in deterministic $O(n^3)$
time and $O(n^2)$ space for $n=|E|+|F|$.
\end{corollary}
\begin{proof}
We recall the potential argument of~\cite[proof of Lemma 6 and Theorem 11(1)]{Y}.
By interchanging the sides of both inputs if necessary, suppose the
right side of $E$ is linear. At a vertex $(U,V)$ an extension
$x\mapsto yx$ changes the count of $y$ in $V$ by $|V|_x-1$ and in
$UV$ by $|UV|_x-2$. All other counts are unchanged. Hence right
linearity and quadraticity persist under extensions, erasures and
cancellations. Reject $F$ if it fails either property.

Write $\Phi(U,V)=|U|+2|V|$ for the potential denoted by $P$ in~\cite{Y}.
The possible pairs
$(|U|_x,|V|_x)$ for an extension are $(1,1),(2,0),(1,0),(0,1)$.
The respective changes in $\Phi$ are $0,-1,-2,-1$.
Erasures and cancellations strictly decrease $\Phi$ as well.
Thus every closed walk from $E$ uses only shared extensions.
These are reversible by Lemma~\ref{lem:rotation}, so it suffices to test
reachability from $E$ to $F$ by Corollary~\ref{cor:shared}.
\end{proof}

\Needspace{18\baselineskip}
\section{Conclusion and future work}\label{sec:scope}

We have shown that length-preserving reachability for regular word
equations is decidable in deterministic $O(n^3)$ time.
The reduction to labeled Rauzy classes works in both directions.
In the labeled problem a determinant over $\F_3$ compares
prescribed labels even when the two reduced vertices differ.

For quadratic equations the same time bound applies to shared
extensions. When one side is linear, these extensions suffice for
mutual reachability under all Nielsen moves. For a general quadratic
equation, the move from $XX=YY$ to $XYX=Y$ changes the counts of
$Y$ on the two sides. Thus a single pair of orders of the shared
variables no longer describes the entire path. Can reachability still be decided
in polynomial time if all length-preserving moves on quadratic equations are allowed?

\section*{AI Usage Disclosure}
OpenAI Codex assisted with developing the mathematical arguments,
searching the literature, drafting and revising the manuscript, and
implementing computational checks. Anthropic Claude checked examples
and selected claims computationally and reviewed the manuscript for
readability.

\end{document}